\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=23pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xcolor,fancyhdr}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{lmodern}}
\usepackage{microtype}
\usepackage[colorlinks=true,breaklinks=true]{hyperref}
\definecolor{ink}{HTML}{142E47}
\definecolor{sea}{HTML}{006863}
\definecolor{rulecol}{HTML}{98B7B7}
\definecolor{pale}{HTML}{EFF6F5}
\hypersetup{urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={Cheng Huang},pdfsubject={Diophantine approximation},pdftitle={Simultaneous exponents at a point and its rational images}}
\setlist{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cE}{\mathcal E}

\newcommand{\wh}{\widehat}

\newcommand{\head}[2]{\noindent{\sffamily\bfseries\color{sea}#1}\quad{\LARGE\bfseries\color{ink}#2}\par\vspace{4pt}}
\newcommand{\sub}[1]{\par\smallskip{\color{sea}\bfseries #1}\enspace}
\newcommand{\note}[1]{\par\medskip{\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep}{\color{ink}#1}}}\par\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .45pt\hfill}}
\begin{document}
{\sffamily\bfseries\color{sea}01 \quad MAIN RESULT}\par\smallskip
{\huge\bfseries\color{ink}Simultaneous exponents at a point\\[2pt]and its rational images\par}
\medskip
{\large Cheng Huang}\par
\sub{Abstract.}
For every finite $\tau>2$, each nonempty open interval contains a
compact set $K$ of Hausdorff dimension $2/\tau$ and infinite measure
in that dimension. For every $\xi\in K$ and every nonconstant rational
function $R$ over $\Q$ of degree $r$, the irrationality exponent of
$R(\xi)$ is $\max(2,\tau/r)$. At each such image the ordinary
simultaneous and polynomial exponents attain their elementary lower
bounds in every degree. The algebraic exponent equals the polynomial
exponent, and both uniform exponents take their Dirichlet values.
The proof combines a rational-centre estimate with an interval
construction using several scales per generation. The main theorem
and its joint level set corollary are formalized in Lean 4.

For a transcendental real $y$, denote its irrationality exponent by
$\mu(y)$. Write $\lambda_d$ for ordinary simultaneous approximation
to $y,\ldots,y^d$, $w_d$ for polynomial approximation and $w_d^*$
for algebraic approximation of degree at most $d$. Hats denote uniform
exponents. Definitions are given on page 2. Say that $y$ has profile
$\mathcal P(u)$ if it is transcendental, $\mu(y)=u$, and for every
integer $d\ge1$ one has
\begin{equation}
 \lambda_d(y)=\max\{1/d,u/d-1\},\quad
 w_d(y)=w_d^*(y)=\max\{d,u-1\},\quad
 \wh\lambda_d(y)=1/d,\quad \wh w_d(y)=d.
\end{equation}

Let $\cE_\tau$ consist of the transcendental $\xi$ satisfying
\begin{equation}
 \liminf_{q\to\infty}q^\tau\min_{p\in\Z}|\xi-p/q|=0
\end{equation}
such that for every nonconstant $R\in\Q(T)$ the value $R(\xi)$ has
profile $\mathcal P(u_R)$, where $u_R=\max\{2,\tau/\deg R\}$.
The degree is the larger degree in a coprime presentation.
The identity map is included.

\note{\textbf{Theorem.} Let $2<\tau<\infty$, $s=2/\tau$, and let $J$
be a nonempty open subset of $\R$. There is a compact set
$K\subset\cE_\tau\cap J$ with
\[
 \dim_H K=\dim_H(\cE_\tau\cap J)=s,\qquad \cH^s(K)=\infty .
\]}
\sub{Further refinement (paper proof only).}
One may require $K$ to lie in a prescribed countable intersection of open
sets having full Lebesgue measure in $J$.

\sub{Corollary.}
For $d\ge1$, $1/d\le b<\infty$ and $d(1+b)>2$, the joint level set
\[
 \{\xi\ \text{transcendental}:\lambda_d(\xi)=b,\ \mu(\xi)=d(1+b)\}
\]
has dimension $2/[d(1+b)]$ in every such $J$. It contains a compact
subset of infinite measure in this dimension there.

\smallskip
{\small\color{sea}\textbf{Verification.} Lean 4 verifies the theorem and
the corollary, including the compact subsets and critical measures.
Page 8 describes the \href{https://github.com/woznickiainslie141-dot/rational-images-lean/tree/6ea3dad500cb91d5177b35aae71df8279a085e1b}{Lean proof and reproduction instructions}.}

\newpage
\head{02}{Definitions and the role of prior results}
For $X\ge1$ and real $t$, let the two tests be
\[
 \begin{array}{ll}
 S_d(y,t,X): &\exists\,q\in\N,\ 1\le q\le X,\quad
 \displaystyle\max_{1\le i\le d}\|qy^i\|_{\R/\Z}\le X^{-t},\\[3pt]
 P_d(y,t,X): &\exists\,0\ne P\in\Z[T],\quad
 \deg P\le d,\ H(P)\le X,\quad |P(y)|\le X^{-t}.
 \end{array}
\]
Here $H$ is maximum coefficient height, and $\|\cdot\|_{\R/\Z}$
is distance to the nearest integer. Take the supremum of $t$
for which the test succeeds at arbitrarily large real $X$ to define
$\lambda_d,w_d$, respectively, and at all sufficiently large real $X$
to define $\wh\lambda_d,\wh w_d$. For positive $t$, bounded witnesses
cannot work along a sequence $X\to\infty$ at a transcendental $y$.
Thus in ordinary approximation we may replace $X$ by the actual
denominator or height. The irrationality exponent is the supremum of
$v$ for $|y-p/q|\le q^{-v}$ with unbounded positive $q$. In particular
$\mu=1+\lambda_1=1+w_1$. Indeed for good linear approximants $qT-p$
we have $H\asymp_y q$, and constant factors disappear in strict cuts.
The exponent $w_d^*$ is the supremum of $t$ for which
$0<|y-\alpha|\le H(\alpha)^{-1-t}$ for infinitely many distinct real
algebraic $\alpha$ of degree at most $d$, with primitive minimal
polynomial height.

\sub{Elementary constraints.}
Dirichlet's simultaneous bound follows by placing $M^d+1$ orbit points
in $M^d$ boxes of side $1/M$, with $M=\lfloor X^{1/d}\rfloor$.
For the dual bound take all $(M+1)^{d+1}$ polynomials with coefficients
in $\{0,\ldots,M\}$. Their values lie in an interval of length
$O_{y,d}(M)$, so two give a nonzero difference of height at most $M$
and value $O_{y,d}(M^{-d})$. Take $M=\lfloor X\rfloor$.
These arguments give $\wh\lambda_d\ge1/d$ and $\wh w_d\ge d$.

A rational approximant of exponent $v$ gives simultaneous errors
$O_{y,d}(q^{d-v})$ at denominator $q^d$. Conversely, if the errors at
$Q$ are at most $Q^{-t}$ with numerators $u_i$ and $t>0$, two tuples
in $\{0,\ldots,\lfloor Q^{1/d}\rfloor\}^d$ have equal dot product with
$(u_i)$ modulo $Q$. Their nonzero difference $(a_i)$ permits the integer
$a_0=-\sum_i a_i u_i/Q$. The polynomial has height $O_{y,d}(Q^{1/d})$
and value at most $dQ^{1/d-1-t}$ in modulus. Passing to strict cuts gives
\begin{equation}
 \max\{1/d,\mu(y)/d-1\}\le\lambda_d(y)
 \le (1+w_d(y))/d-1 .
\end{equation}
For the upper bound it suffices to consider $t>1/d$, when the last
value tends to zero. Also $w_d\ge\max(d,\mu-1)$ by including linear forms.

\sub{Scope.}
The one-degree spectrum in \cite{H} is the starting point.
Bugeaud \cite[Cor.~2.3]{B} obtained simultaneous equalities through a
fixed degree $n$ for $w_1>2n-1$. Schleischitz \cite[Thms.~1.6, 1.12, 5.1]{S}
determined the simultaneous exponents above one and gave uniform bounds.
He studied the joint
spectrum in \cite{S2}. Here the same compact set supports every map and
every degree. We do not prescribe an arbitrary sequence of exponents.
For instance, at $\tau=8$ we obtain a common compact set of dimension
$1/4$ on which the irrationality exponents at $\xi,\xi^2,\xi^4$ are
$8,4,2$, respectively. The scope of the corollary is discussed on page 7.

\newpage
\head{03}{A uniform estimate for rational images}
Work initially in $(0,1)$. For almost every transcendental $x$ we have
the following input from \cite[Lemma 4.1]{H}. For each fixed integral
polynomial row $D$ of length $m$, $\eta>0$, and all sufficiently large
reduced $z=p/q$ (meaning $q$ large) with $|x-z|<q^{-2}$,
\begin{equation}
 |D(z)v|\ge H^{1-m}(qH)^{-\eta}
 \quad(v\in\Z^m,\ D(z)v\ne0,\ H=\|v\|_\infty).
\end{equation}
We may take $z\in(0,1)$ eventually. Fix a nonconstant $R=A/B$, with $A,B\in\Z[T]$
coprime over $\Q$, of maximum degree $r\ge1$. Both $B(x)$ and
$R'(x)$ are nonzero. On a small interval around $x$, $R$ is monotone
and bi-Lipschitz by the mean value theorem. We also impose at $y=R(x)$
\begin{equation}
 |P(y)|\gg_{y,d,\eta} H(P)^{-d-\eta}\qquad
 (0\ne P\in\Z[T],\ \deg P\le d,\ \eta>0).
\end{equation}
Indeed \cite[\S4]{H} gives this almost everywhere in $(0,1)$.
Integer shifts preserve polynomial degree and change height by at most
fixed factors. Countably many local inverse Lipschitz charts off poles
and critical points pull back null sets to null sets. All maps, degrees
and positive rational losses form a countable list.

\sub{Reduced image denominators.}
Write $R(z)=b/c$ in lowest terms, $c>0$. Then $c\asymp_{x,R}q^r$.
Homogenize $A,B$ to degree $r$. They have no common projective zero.
On each affine chart use a polynomial B\'ezout identity over $\Q$.
Clearing denominators and homogenizing to a common sufficiently high
degree puts $D_0 X^m,D_0 Y^m$ in the integral homogeneous ideal of the
pair for a fixed nonzero integer $D_0$. Since $(p,q)=1$, the common
divisor of their values divides $D_0$. The homogeneous denominator has
size $q^r|B(z)|\asymp q^r$. This argument also works at the final
transcendental point for any sequence $z$ approaching it.

\sub{A supremum bound.}
Fix $0<a\le1$ and let $I=[z-aq^{-\tau},z+aq^{-\tau}]$.
Set $w=\max(d,\tau/r-1)$. For $C,\nu>0$, uniformly in $q\ge q_0$ and
integers $t\ge t_0$, every nonzero integral $P$ of degree at most $d$
and height $H\le e^{Ct}$ satisfies
\begin{equation}
                    \sup_{R(I)}|P|\ge H^{-w} e^{-\nu t}.
\end{equation}
Choose $L>C(d+2)+1$ and $0<\eta<1$ with $\eta(L+C)<\nu/2$.
If $\log q\ge Lt$, the variation from $R(x)$ to $R(z)$ is
$O(Hq^{-2})=o(H^{-d-\eta})$ since $C(d+1+\eta)<2L$.
Apply (5) and $H^{-\eta}\ge e^{-C\eta t}$.

Otherwise factor $P=(cT-b)^kP_0$ with $P_0(b/c)\ne0$.
Gauss's lemma gives integrality. Each division by $T-b/c$ costs a
bounded factor by synthetic division at a bounded point, so
$1\le H_0=H(P_0)\ll Hc^{-k}$. Apply (4) to the padded coefficient
vector of $P_0$ and the row $(B^d,AB^{d-1},\ldots,A^d)$, dividing
out $B(z)^d$. The image contains $[b/c-h,b/c+h]$ for $h\asymp a q^{-\tau}$.
Interpolation on $[-1,1]$ bounds the coefficient of $U^k$ in $P(b/c+hU)$
by a fixed multiple of the supremum. Since $r(w+1)\ge\tau$ and
$ch\gg c^{-w}$, we get
\[
 \sup_{R(I)}|P|\gg(ch)^k |P_0(b/c)|
 \gg c^{-kw}H_0^{-w}(qH_0)^{-\eta}
 \gg H^{-w}e^{-\eta(L+C)t}.
\]
Here $(qH_0)^{-\eta}\gg e^{-\eta(L+C)t}$ and
$c^{-kw}H_0^{-w}\gg H^{-w}$. The coefficient used above is exactly
$(ch)^kP_0(b/c)$. Constants may depend on $a$. Increasing $t_0$ proves (6).

\newpage
\head{04}{Closed tests and open requirements}
For each $R,d$ and positive rational $\eps$ define the closed set $B_t$
to consist of poles and points $v$ satisfying $P_d(R(v),w+\eps,e^t)$.
For fixed $t\in\N$ only finitely many polynomials occur. In the notation
of page 3, for some $C_0,\beta>0$ and independent thresholds,
\begin{equation}
             |B_t\cap I|\le C_0e^{-\beta t}|I|\qquad(q\ge q_0,\ t\ge t_0).
\end{equation}
Here $|\cdot|$ denotes length. To see this, repeat the proof of
\cite[Prop.~5.3]{H} on $R(I)$ using (6). Explicitly, choose
$0<\delta<\eps/(2w)$, $N=(1+\delta)t$,
$\gamma=\min(\delta,\eps-w\delta)$, $L_y=(1,y,\ldots,y^d)$.
Stack $e^{wN}L_y$ over $e^{-N}\mathrm{Id}_{d+1}$ to form $g(y)$.
Witness vectors have images of norm at most $e^{-\gamma t}$. For
an integral frame $F$ of rank $k$ let $D=[F]_k$ denote its maximum
absolute $k$-row minor. If $D\ge e^{kN}$ coefficient minors suffice.
Otherwise \cite[Lemma 5.2]{H} supplies a nonzero vector in its lattice
of height $H\le kD^{1/k}\le e^{(2+\delta)t}$ for large $t$.
Apply (6) with $\nu=\gamma/8$ and expand the minors using the first row. This gives
\[
 \sup_{R(I)}[gF]_k\ge
 e^{(w+1-k)N}\frac D{kH} H^{-w}e^{-\nu t}
 \gg e^{(w+1-k)N}D^{1-(w+1)/k}e^{-\nu t}\ge e^{-\nu t}
\]
where the last inequality compares the expression after $\gg$, since
$k\le w+1$. This exceeds $e^{-k\gamma t/4}$ for large $t$ after allowing
for the fixed constant. Use \cite[Prop.~2.3]{H} with
$\rho=e^{-\gamma t/4},\theta=e^{-\gamma t/2}$. Pull back by the inverse
Lipschitz bound, using $|R(I)|\ll |I|$. This proves (7).

\sub{Obtaining algebraic approximants at typical points.}
We give a direct argument to avoid needing a uniform transference theorem.
Fix $d$ and rational $0<\sigma<1/4$. Almost everywhere in $y$, for
all sufficiently large integers $n$ there is no nonzero $P\in\Z[T]$ with
\[
 H(P)\le e^n,\qquad |P(y)|\le e^{-(d-\sigma)n},\qquad
 |P'(y)|\le e^{(1-2\sigma)n},\qquad \deg P\le d .
\]
Indeed use the positive-minor case of \cite[Lemma 3.1, proof]{H} on
the rows $P,P',a_2,\ldots,a_d$ with weights $d-\sigma,-1+2\sigma,-1,\ldots,-1$.
This matrix has determinant one. On any nonzero rational $k$-plane
with $k\le d$ the evaluation row is nonzero over $\Q(T)$, so it extends
to a minor of weight at least $d-\sigma-(k-1)>0$. At full rank the sum
is $\sigma$. More explicitly, subtract a sufficiently small common
positive number from the weights so that these selected minor sums
stay positive. The scaled minors then have eventual supremum at least
one, uniformly by integrality and bounded degree. The tests yield an
exponentially short vector. Proposition 2.3 of \cite{H} and summation
exclude this for almost every point at all late times. The same proof works on each bounded interval with integral
endpoints by interpolation, or by shifting the matrix variable.

The dual box argument at $M=\lfloor e^n\rfloor$ now gives $P$ with
$|P(y)|\le C e^{-dn}$ and $|P'(y)|>e^{(1-2\sigma)n}$. On the interval of
radius $h=4C e^{-(d+1-2\sigma)n}$ around $y$, $|P''|\ll_{y,d}e^n$.
Since $e^nh=o(e^{(1-2\sigma)n})$, the derivative keeps its sign and
at least half its initial modulus. Thus $P$ has a real root within $h$.
Its primitive minimal polynomial has height $\ll_d e^n$ by Gauss's
lemma and the fixed-degree factor bound proved on page 5.

\newpage
\head{05}{Choosing the intervals}
\sub{Completing the open conditions.}
For nonzero real polynomials $F,G$ of degrees at most $d$ one has
$H(FG)\gg_d H(F)H(G)$. Normalize each height to one. The product height
is continuous and positive on the compact product of the two unit spheres.
Since any nonzero integral cofactor has height at least one, this proves
the factor bound on page 4. At transcendental $y$ the roots obtained
there are distinct along a subsequence, and have unbounded heights by
finiteness. For any $\eps>0$ take $2\sigma<\eps$. We have proved the
existence almost everywhere of arbitrarily high real algebraic
approximants of degree at most $d$ with error $< H(\alpha)^{-d-1+\eps}$.

Take a common Borel conull set $G\subset(0,1)$ satisfying the preceding
typical properties, including this last one at all $R(x)$ by the chart
argument. Remove algebraic points. By (5) each $x\in G$ eventually avoids
each closed test. For every $R,d$, rational $\eps>0$ and integer $N\ge1$
take the following two open requirements, off the poles, at $y=R(x)$.
\begin{enumerate}[label=(\roman*)]
\item For some real $X>N$ both $S_d(y,1/d+\eps,X)$ and
$P_d(y,d+\eps,X)$ fail.
\item For some real algebraic $\alpha$ of degree at most $d$ and height
$>N$ one has $0<|y-\alpha|<H(\alpha)^{-d-1+\eps}$.
\end{enumerate}
For fixed $X$ the two failures are open by finiteness and continuity of
distance to $\Z$. Arbitrary unions of open sets are open. Condition (i)
holds on $G$ by (5) and (3), and (ii) holds by construction. Restrict
to a closed interval $J_0$ of positive length inside the given open
domain in $(0,1)$. Adjoin any prescribed relatively conull open conditions,
shrinking $G$ so it is conull on $J_0$ and satisfies all requirements.
List the open requirements as $O_j$, the closed tests as $B_{j,t}$,
and the real algebraic numbers as $\alpha_j$, starting at $j=1$.

\sub{A parent at step $j$.}
Start with mass one on $J_0$. A closed parent $P$ has length $p>0$,
mass $m>0$ and thresholds $T_i$ for $i<j$ inherited along its branch.
At least $3p/4$ of $P$ lies in $G$ and avoids all those tails
$B_{i,t}$, $t\ge T_i$. Choose $T_j$ large enough to retain at least
$2p/3$, by eventual avoidance and continuity from below. Exclude the
endpoints and $\alpha_j$. Call the survivors $A_P$.

Fix $a=1/j$. At each $x\in A_P$ take arbitrarily late continued fraction convergents
with $|x-z|<q^{-2}$ and put
\[
 E=[z-q^{-2},z+q^{-2}],\qquad D=[z-aq^{-\tau},z+aq^{-\tau}].
\]
For all sufficiently late choices $E\subset\operatorname{int} P\cap O_j$
and $E$ misses $\alpha_j$. Choose $M>j$ at $x$ so (7) bounds the total
relative loss in $D$ from all $i\le j$, $t\ge M$, by $1/4$ once $q$
is large. The finitely many $B_{i,t}$, $T_i\le t<M$, miss the whole
$E$ eventually by closedness. Thus $D$ inherits the $3/4$ condition and
misses every $B_{i,t}$ with $i\le j$, $T_i\le t\le j$ in its entirety.
The two uses of the interval are distinct. The individual open and
closed requirements hold everywhere on the child. The infinite
tails need only leave a large supply of points for the next step.
The cutoff $M$ may depend on $x$ and need not be shared by siblings.

\newpage
\head{06}{A compact set of infinite critical measure}
We adapt the sublevels of the mass transference construction
\cite[\S5]{MV}. In each parent choose finitely many batches as follows.
Write $e=|E|$, $\ell=|D|$, so exactly
$e=A_j\ell^s$, $A_j=2^{1-s}j^s$. Choose an integer $L\ge1$ with
\begin{equation}
                       12 A_j m/(Lp)\le 2^{-j}.
\end{equation}
Use $L$ batches. In each require $q\ge j$, $\ell/e\le 1/(100L)$,
and $e$ smaller than every preceding batch's child length in this parent.
These are possible since $\tau>2$. Require $E$ to miss the closed
concentric triples of all previously selected children in this parent.

Within each batch select disjoint closed $E$ with $\sum e\ge p/12$.
Indeed earlier triples have total length at most $3p/100$ since each
batch has $\sum e\le p$. Outside them more than $p/2$ of $A_P$ remains.
Every such point lies inside an arbitrarily small eligible $E$ by
page 5. The pairs are countable, being indexed by rationals. A finite
family thus covers more than $p/3$. Repeatedly keep a longest interval
and discard all meeting it. Each discarded interval lies in the
concentric triple of the one kept, proving the stated lower bound.
The triples $3D$ are disjoint within and across batches since $3D\subset E$.

Keep all children $D$ and give each mass $m e/\sum e$, with the sum
over all $L$ batches of its parent. Mass is conserved. By (8)
\begin{equation}
                   m(D)\le 12m e/(Lp)\le 2^{-j}\ell^s.
\end{equation}
Iterate. The level unions are nested nonempty compact sets. Their
intersection $K$ meets every retained interval, by compactness applied
to its descendants. The mesh tends to zero since $\ell\le p/100$.

\sub{Intervals between scales.}
Fix $h\ge1$. For all sufficiently short open intervals $V$ of length
$u>0$, at most one level-$h$ interval meets $V$, by finite separation.
At any deeper level of mesh $\le u$, sum the masses of its intervals
meeting $V$. Starting at level $h$, follow the unique touched child
until none is touched, the parent has length $p\le u$, or at least two
children are touched. In the first two cases the sum is zero or at most
$2^{-h}u^s$ by (9). In the last case let the children be at level $j>h$.
Disjoint triples force each touched child to have length $\le u$.
In each batch the touched intervals with $e\le u$ have enlarged intervals
in the $u$-neighbourhood of $V$, hence total $e\le3u$. All touched
children with $e>u$ belong to at most one batch by the ordering of scales.
At most two disjoint intervals longer than $u$ can meet $V$ there.
Thus the sum of descendant masses is at most
\[
 36m u/p+2\cdot2^{-j}u^s
 \le 37\cdot2^{-h}u^s ,
\]
using $m\le2^{-h}p^s$ and $u<p$.

Any sufficiently fine open interval cover of $K$ has a finite subcover.
Choose a level deeper than $h$ of mesh below its shortest length.
Every interval at that level meets $K$, so summing gives
$1\le37\cdot2^{-h}\sum u_i^s$. Arbitrary countable covers of less
than half the diameter cutoff can be enlarged to open intervals
with arbitrarily small extra $s$-cost. Increase the $i$th nonempty
diameter by at most $\epsilon 2^{-i/s}$, using
$(u+v)^s\le u^s+v^s$ also for singletons.
Letting $h\to\infty$ proves $\cH^s(K)=\infty$.

\newpage
\head{07}{The profile and the joint level set}
Fix $\xi\in K$. The closed child at step $j$ misses $\alpha_j$ and lies
in $O_j$. For any $i$ and $t\ge T_i$ along its branch, every child at
step $j\ge\max(i,t)$ misses $B_{i,t}$. Thus $\xi$ passes every activated
tail. Its approximating denominators satisfy $q_j\ge j$ and the constants
in (2) are bounded above along these approximants by $1/j$.

\sub{All images.}
A nonconstant rational function over $\Q$ takes a transcendental
argument to a transcendental value. Otherwise some nonzero
$A-YB$ with algebraic $Y$ vanishes at that argument. Put
$y=R(\xi)$ and $u=u_R$. Avoidance of the closed tests gives
$w_d(y)\le w=\max(d,u-1)$. Indeed if $v>w$, choose a positive rational
$\eps<v-w$. For large $H$ we have
$(w+\eps)\lceil\log H\rceil\le v\log H$, so a polynomial witness
of exponent $v$ would fail the required avoidance.

The centres $z_j$ converge to $\xi$. Once more $R(z_j)=b_j/c_j$ in lowest
terms has $c_j\asymp q_j^r$ and $|y-b_j/c_j|\ll q_j^{-\tau}$.
Passing to every smaller exponent and applying Dirichlet gives
$\mu(y)\ge u$. The $d=1$ upper bound gives equality. Now (3) and the
linear lower bound give the claimed $\lambda_d$ and $w_d$. Open
requirements (i) and the two Dirichlet bounds give the uniform equalities.
Requirement (ii) gives $w_d^*(y)\ge d$, while rational approximants give
$w_d^*(y)\ge u-1$. If a real algebraic $\alpha$ approaches $y$, its
primitive minimal polynomial $F$ has derivative $O_{y,d}(H(F))$ on the
segment between them. Consequently $|F(y)|\ll H(F)|y-\alpha|$,
so $w_d^*(y)\le w_d(y)$. Thus $K\subset\cE_\tau$.
In this argument the rational estimates at the final point use only
continuity, nonvanishing of the denominator and the degree calculation.
The generic lower estimate (5) is imposed only on the auxiliary points.

\sub{Upper bound and localization.}
On each bounded interval, $\{\mu\ge\tau\}$ is covered for every
sufficiently large $Q$ by $O(q)$ intervals of radius $q^{-\tau+\eta}$
per $q\ge Q$, using any fixed small $\eta>0$. For $v>s$ choose
$v(\tau-\eta)>2$. The $v$-cost is $O(\sum_{q\ge Q}q^{1-v(\tau-\eta)})=o(1)$.
Countably many bounded intervals suffice. Integer translation preserves
(2) and permutes the rational maps by precomposition without changing
their degrees. Translate a small subinterval of the given $J$ into $(0,1)$
and translate any extra open requirements with it. This proves the theorem.

\sub{The corollary and known ranges.}
Take $\tau=d(1+b)$. Formula (1) for the identity gives the lower
bound including the compact subset. The same rational cover gives the
upper bound. This does not give the upper bound for $\lambda_d=b$ alone.

There is overlap with earlier results. Whenever the upper level sets
$\{\lambda_d\ge t\}$ have dimension at most $2/[d(1+t)]$ for every
$t>b$, the joint conclusion without the compactness assertion already
follows from Jarn\'ik's theorem \cite[\S1]{MV}. Indeed $\{\mu=\tau\}$
has locally infinite $\cH^{2/\tau}$ measure by that theorem and subtraction
of the higher levels. On it (3) gives $\lambda_d\ge b$, and the countable
union of the upper levels $t=b+1/k$ has zero $\cH^{2/\tau}$ measure.
This applies for $d\ge2$, $b\ge(d+4)/(3d)$ by \cite[pp.~366--367]{BB},
and for $d=3$, $b\ge2/3$ by \cite[Thm.~1]{BS}. At $d=1$ the two
constraints coincide.

\newpage
\head{08}{Formal scope and references}
\sub{What the certificate proves.}
The Lean 4 formalization extends the library for \cite{H} at commit
\href{https://github.com/woznickiainslie141-dot/bugeaud-laurent-lean/tree/43d9d451ea8ce1c7f36692edc2c5f443e524a468}{\texttt{43d9d451ea8c}}.
The \href{https://github.com/woznickiainslie141-dot/rational-images-lean/tree/6ea3dad500cb91d5177b35aae71df8279a085e1b}{complete Lean project} for this paper is pinned at
\href{https://github.com/woznickiainslie141-dot/rational-images-lean/tree/6ea3dad500cb91d5177b35aae71df8279a085e1b}{\texttt{6ea3dad500cb}}.
The statements are in \texttt{Paper2Target.lean}. The module
\href{https://github.com/woznickiainslie141-dot/rational-images-lean/blob/6ea3dad500cb91d5177b35aae71df8279a085e1b/PaperTwo/Final.lean}{\texttt{PaperTwo.Final}} proves \texttt{main\_result} and
\texttt{joint\_result} in the namespace \texttt{PaperTwo}. Their
conjunction is \texttt{PaperTwo.paper\_two}.

The first result gives a single compact set in each nonempty open
$J\subset\R$. Every point satisfies (2) and the full profile (1) for
itself and for every nonconstant rational function over $\Q$.
A coprime presentation uses integer polynomials after clearing
denominators. The second result gives the joint level set, including
$b=1/d$ for $d>1$. Both results specify the dimension and infinite
critical measure of the compact set and of the corresponding locus in $J$.
The extra intersection with prescribed open sets on page 1 lies
outside these two statements.

\sub{Conventions and checks.}
Strict lower and upper cuts specify suprema. For $w_d^*$ the witnesses
are real roots of primitive irreducible integer polynomials of degree
between $1$ and $d$. Transcendence forces unbounded heights as the
error tends to zero. The development uses Lean and mathlib 4.35.0.
The verification script \texttt{verify\_paper2.py} checks the signatures
and axiom dependencies and exports the proof. Lean accepted the export
in both default and paranoid modes. The only axioms reported were
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\sub{Provenance.}
Cheng Huang directed the project. OpenAI Codex (GPT-6.3 Astra)
developed the main arguments, drafted the manuscript and produced the
initial Lean development. A separate AI coding agent completed the Lean
formalization. The certificate verifies the stated formal results.
No independent step-by-step human verification of the proofs is claimed.

\end{document}